\documentclass[11pt]{article}
\newcommand{\papertitle}{Weighted Pl\"ucker stability on uniform matroids and their 2-sums}
\newcommand{\runningtitle}{Weighted Pl\"ucker stability \enspace / \enspace Uniform matroids and trees}
\newcommand{\printedtitle}{Weighted Pl\"ucker stability on\\uniform matroids and their 2-sums}
\pdftrailerid{}
\usepackage[letterpaper,hmargin=1.03in,top=1.02in,bottom=1.03in,headheight=15pt,headsep=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,tikz,fancyhdr,titlesec}
\usepackage[font=small,labelfont=bf,format=plain]{caption}
\usepackage{enumitem}
\definecolor{ink}{HTML}{192F42}
\definecolor{sea}{HTML}{006960}
\definecolor{rust}{HTML}{A74024}
\definecolor{mist}{HTML}{EAF4F2}
\definecolor{slate}{HTML}{455C71}
\usepackage[pdfencoding=auto,psdextra,colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea]{hyperref}
\hypersetup{pdfauthor={Adam Guetz},pdftitle={\papertitle},
  pdfsubject={Weighted Pluecker participation on the positive Grassmannian}}
\titleformat{\section}{\color{ink}\Large\sffamily\bfseries}{\textcolor{sea}{\thesection}}{0.65em}{}
\titleformat{\subsection}{\color{sea}\large\sffamily\bfseries}{\thesubsection}{0.65em}{}
\titleformat{\subsubsection}{\color{ink}\normalsize\sffamily\bfseries}{\thesubsubsection}{0.65em}{}
\titlespacing*{\section}{0pt}{2.1ex plus 1ex minus .2ex}{.85ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .7ex minus .2ex}{.68ex}
\titlespacing*{\subsubsection}{0pt}{1.3ex plus .65ex minus .2ex}{.45ex}
\setlist{leftmargin=*,itemsep=.35ex,topsep=.5ex}
\newtheoremstyle{statement}{7pt}{6pt}{\itshape}{}{\sffamily\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{statement}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ov}{\mathcal O}
\newcommand{\scor}{\mathcal S}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\hh}{\mathrm h}

\newcommand{\dd}{\mathrm d}

\newcommand{\bfone}{\mathbf 1}

\DeclareMathOperator{\Gr}{Gr}

\newcommand{\parthead}[1]{\subsubsection*{#1}}
\newcommand{\paperbegin}{%
  \title{\vspace{-2.5em}\sffamily\bfseries\color{ink}\printedtitle}
  \author{Adam Guetz\thanks{Learned Response Labs. ORCID
   \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}.
   Correspondence to \href{mailto:learnedresponselabs@gmail.com}{\texttt{learnedresponselabs@gmail.com}}.
   See ``A note on process'' for authorship and review status.}}
  \date{December 22, 2026}
  \maketitle\vspace{-1.15em}}
\newcommand{\processnote}{%
\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems.
The proofs, text, software and other artifacts of this program were primarily
generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code)
operating adversarially: results were reviewed in multi-model audits, each system
checking work produced by the other. The author designed and directed the research
program. The accompanying computations have the specific roles described in the text.

The decision to circulate this paper, and the judgment that the process behind it
makes the results worth a referee's time, are the author's. The results are
offered as proof candidates pending external review. No priority claim is made.

\medskip\noindent{\small\textcopyright\ 2026 Adam Guetz. Text and original figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The accompanying software is licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.}}

\begin{document}
\paperbegin

\begin{abstract}
We study the loss of weighted Pl\"ucker participation away from a
maximizing plane. On a uniform cell of rank $k$ the sharp coefficient
against squared overlap loss is $1-x_{k+1}/x_{k-1}$ for $k\ge2$, where
the $x_j$ are ordered roots of an angle equation. Equal weights minimize
the coefficient at fixed size. Consecutive parallel expansion, series
expansion and positive duality transport the sharp coefficient exactly.
For general ordered 2-sums, moving the two flags at a cut together can
reduce it. We give a lower bound depending only on the smaller of rank
and corank, valid for every positive weighting on every 2-level
positroid. The key comparison charges a change in the probability of each
cut to the log score loss of the full plane. Every other positroid has
weightings at which the coefficient is arbitrarily small, so a positive
bound independent of the weights exists exactly for 2-level positroids.
\end{abstract}

\section{Stability of a maximizing plane}\label{sec:problem}
A positroid cell $S_M$ consists of real $k$-planes with nonnegative
ordered maximal minors and given basis support $M$ on $n$ labels.
Use the ordinary closure of the cell, and represent a plane by its
nonnegative Euclidean unit Pl\"ucker vector $p$, with zeros off the
support. For positive conductances $w_i$ set $w_I=\prod_{i\in I}w_i$ and
\[
 Z=\sum_{I\in M}w_I,\qquad
 \scor(p)=\left(\sum_{I\in M}\sqrt{w_I}\,p_I\right)^2,\qquad
 F=\max_{p\in\overline S_M}\scor(p).
\]
For a unique optimizing vector $u$ write $\ov(p,u)=\ip pu^2$. This is
the product of the squared cosines of the principal angles, so $1-\ov$ is the
squared Binet--Cauchy distance \cite[Section 1]{FRS}.
The sharp stability coefficient on a positive-dimensional cell is
\begin{equation}\label{eq:def}
 C_*=\inf_{p\ne u}\frac{1-\scor(p)/F}{1-\ov(p,u)} .
\end{equation}
A singleton imposes no constraint. We use coefficient one there in
transport formulas. The loss in \eqref{eq:def} varies with the competing
plane. The quantity $D=\log(Z/F)$ instead compares the optimal score with
the squared norm of the objective.

The uniform unit-weight problem is treated in \cite{cyclic,quantitative}.
The sign kernel and positivity argument of \cite[Theorem 2]{boundary}
supply a useful description of the maximizing plane at general weights.
We include the spectral argument to identify exactly which two consecutive
singular pairs govern stability. Section~\ref{sec:flags} maximizes over
the two flags at a cut and bounds the curvature of $\log F$ in the log
weights. The subsequent entropy comparison needs both marginals
at a cut, including the tilted marginal away from the optimum.

\begin{theorem}[Uniform coefficients]\label{thm:uniform}
Let $U_{k,q}$ have all $k$-subsets as bases, $1\le k<q$. For $1\le j<q$
define $x_j>0$ by
\[
 \theta(x_j)=\frac{j\pi}{2},\qquad
 \theta(s)=\sum_{i=1}^q\arctan(w_i/s),\qquad x_q=0.
\]
The optimizer is unique and strictly positive. For $k=1$ the coefficient
is one. For $k\ge2$,
\begin{equation}\label{eq:sharp}
 C_*=1-\frac{x_{k+1}}{x_{k-1}}\ \ge\
 1-\frac{\cot((k+1)\pi/(2q))}{\cot((k-1)\pi/(2q))}
 \ \ge\ \frac{2}{k+1}.
\end{equation}
Equal weights attain the first bound and are necessary for equality
when $k\le q-2$. The last bound is sharp over unrestricted sizes.
\end{theorem}

\begin{theorem}[A uniform estimate on trees]\label{thm:tree}
Suppose $M$ is a 2-level positroid. Put $d=\min(k,n-k)$. At every
positive weighting the unique optimizer belongs to $S_M$. On the entire
closure, for $d\ge2$,
\begin{equation}\label{eq:tree}
 1-\scor(p)/F\ \ge\
 \frac{2}{d+1+4(3d-1)(d-2)}\,(1-\ov(p,u)).
\end{equation}
For $d\le1$ the two losses agree. For a connected component with at least
two labels and an ordered tree of uniform vertices, write $k$ for its
rank, $E$ for the number of edges, and $C_v$ for the sharp uniform
coefficients at the induced optimal weights. Then
\begin{equation}\label{eq:edges}
 \frac{\min_v C_v}{1+\beta_k E}\le C_*\le\min_v C_v,\qquad
 \beta_k=\frac{k+\sqrt{k^2+4}}{2}<k+1 .
\end{equation}
\end{theorem}

That every maximizer in Theorem~\ref{thm:tree} is interior also follows from
\cite[Section 3]{interior}, by the same pair of flags at a 2-sum. That paper
characterizes the positroids with this property and leaves uniqueness open.

The estimate does not extend to any other positroid. By
Theorem~\ref{thm:none}, a positroid that is not 2-level has weightings at
which $C_*$ is as small as we like. The maximizers on a whirl are always interior
\cite[Section 3]{interior}, so interiority alone gives no uniform estimate.

Here 2-level means that the vertices of the basis polytope lie on just
two parallel levels relative to each facet. Equivalently, the underlying
matroid can be built from uniform matroids by direct sums and 2-sums
\cite[Theorem 3.9]{GS}. Section~\ref{sec:order} explains how to respect
the given cyclic order. At $d=2$ the bound $2/3$ is sharp over all sizes.
Section~\ref{sec:witness} gives an explicit rank-three obstruction to
retaining $2/3$, even for one cut with equal external weights.

\section{The sharp uniform bound}\label{sec:spectral}
Set $g_i=\sqrt{w_i}$, $A_{ij}=g_ig_j\operatorname{sgn}(j-i)$, and
$\Omega=\sum_{i<j} A_{ij} e_i\wedge e_j$. Orient singular pairs so
that their skew pairing is positive. The first-row expansion of the
Pfaffian of every even principal submatrix of the unweighted sign matrix
is an alternating sum of an odd number of ones, inductively starting
from the empty Pfaffian. Hence the height form is $\Omega^m/m!$ for
$k=2m$, and $g\wedge\Omega^m/m!$ for $k=2m+1$.

\subsection{Two interlaced spectra}
The nonzero singular values of $A$, once per pair, are $x_1,x_3,\ldots$
with indices below $q$. Indeed, expansion in principal minors gives
\[
 \det({\rm i}s I-A)={\rm i}^q\operatorname{Re}\prod_i(s+{\rm i}w_i).
\]
The strictly decreasing angle sum gives distinct roots of the indicated
parity and accounts for all nonzero eigenvalues. Let $K$ denote the
compression of $A$ to $g^\perp$. Bordering $\lambda I-A$ by a first
row $g^{\mathsf T}$, first column $-g$ and zero corner gives
\[
 \|g\|^2\det(\lambda I-K)
 =\det\begin{pmatrix}0&g^{\mathsf T}\\-g&\lambda I-A\end{pmatrix}
 =\sum_{j\ {\rm odd}}e_j(w)\lambda^{q-j}.
\]
The first equality uses a basis aligned with $g$ and the second uses
the bordered Pfaffians. Substitution of $\mathrm i s$ now selects the
imaginary part of the same product, giving $x_2,x_4,\ldots$ for $K$.

For $k=2m$, a squared Pfaffian on a frame equals the determinant of
its skew compression. Thus on simple unit vectors the squared height is
$\ip{p}{(\wedge^{2m}A)p}$. The symmetric operator has eigenvalues given
by products of $2m$ eigenvalues of $A$. Its largest is simple, the
product of the first $m$ squared pair values, on the wedge of those
pairs. Every other eigenvalue is at most $\rho=x_{k+1}/x_{k-1}$ times
this value, since at least one selected factor is replaced by an outside
one. A missing next pair gives zero.

For $k=2m+1$, contraction $\iota_{g/\|g\|}p$ has norm $t\le1$ and, if
nonzero, is $t$ times the unit wedge of the intersection with $g^\perp$.
The same calculation uses $K$ on that intersection. The optimum adds
the $g$ line. The corresponding symmetric operator is
\[
 T=(g\wedge\,\cdot\,)(\wedge^{2m}K)\iota_g.
\]
On wedges containing $g/\|g\|$ its spectrum is the even compound
spectrum of $K$ multiplied by $\|g\|^2$. It vanishes on the perpendicular
summand. This again gives the ratio $\rho$ for $k>1$. At $k=1$ the
normalized score is exactly the squared overlap with $g/\|g\|$.

\subsection{Positivity and the spectral gap}
For completeness we recall the positivity calculation of
\cite[Theorem 2]{boundary}. Every even minor of the sign matrix is
nonnegative. For disjoint row and column labels the rows consist of
$r_j$ minus signs followed by plus signs, with $r_j$ nondecreasing.
Repeated rows and the presence of two opposite rows give zero. In size
$2m$ the remaining lists are $(0,\ldots,2m-1)$ and $(1,\ldots,2m)$.
Consecutive row subtraction gives $2^{2m-1}$ in both cases.
For overlapping sets, shift each tied column immediately left or right,
independently. Multilinearity expresses the desired determinant as the
average. If the sets differ by one exchange, some choice strictly
interlaces the two lists. Indeed, for an extra row $a$ before an extra
column $b$, shift common columns left between $a,b$ and right elsewhere.
Transposition treats the reversed order. The exchange minor is therefore
positive, and positive diagonal scaling preserves these signs.

For odd rank, contractions and exterior multiplication remove the two
orthogonal projections in the compression defining $T$. Expansion in the
contracted indices gives
\[
 T_{I,J}=\det\begin{pmatrix}
 0&g_J^{\mathsf T}\\-g_I&A_{I,J}
 \end{pmatrix}.
\]
This too is an even minor of a positively scaled sign matrix, with one
first label adjoined to both lists. Thus both parity operators have
nonnegative entries and a connected graph of positive exchanges. Taking
absolute values of a top eigenvector cannot decrease its Rayleigh
quotient. The eigenvector equation propagates strict positivity, and
simplicity fixes the orientation of the top wedge $u$.

Set $\epsilon=k\bmod 2$. In particular
\begin{equation}\label{eq:value}
 F=\left(\sum_iw_i\right)^\epsilon
   \prod_{a=1}^{\lfloor k/2\rfloor}x_{2a-1+\epsilon}^{\,2}.
\end{equation}
Splitting the quadratic form into the top line and its perpendicular
gives $\scor/F\le\ov+\rho(1-\ov)$. The argument applies even to the
signed height squared of real planes. In odd rank the contraction
multiplies both the normalized score and the squared overlap by $t^2$,
so it contributes an additional nonnegative surplus $\rho(1-t^2)$.

\subsection{Sharpness and the weights}
Rotate both vectors of the last selected oriented pair toward the
corresponding vectors of the next pair by angle $s$. The other selected
vectors stay fixed. Strict positivity persists for small $s$, the squared
overlap is $\cos^4s$, and the height divided by its maximum is
$\cos^2s+\rho\sin^2s$. The ratio in \eqref{eq:def} tends to $1-\rho$.
Without a next pair the normalized score equals the squared overlap identically.

For rank two there is a useful remainder. Write $c=\ip pu$ and let
$\alpha,\gamma$ be the principal angles. The projected area in the top
pair is $c=\cos\alpha\cos\gamma$. The area projected onto its orthogonal
complement is $\sin\alpha\sin\gamma\le1-c$. The remaining skew form
has norm $\rho\sqrt F$, so
\[
 1-\scor/F\ \ge\ (1-\rho)(1-c^2)+\rho(1-\rho)(1-c)^2 .
\]
When $\rho>0$ only $u$ gives equality in the original linear bound.

For $k+1<q$, let $\phi_i=\arctan(w_i/x_{k-1})$. The function $f(z)=\arctan(\tan z/\rho)$ is strictly concave on $(0,\pi/2)$ since $f'(z)=\rho/(\rho^2\cos^2z+\sin^2z)$ decreases. Hence
\[
 \frac{(k+1)\pi}{2q}=\frac1q\sum_i f(\phi_i)
 \le f\left(\frac{(k-1)\pi}{2q}\right).
\]
This gives the cotangent bound. Strict increase of $\tan z/z$ gives $\rho<(k-1)/(k+1)$. Equal weights with $q\to\infty$ approach equality. The missing-pair case is immediate.
This completes Theorem~\ref{thm:uniform}.

\section{Transport and electrical reductions}\label{sec:transport}
Before considering a cut with two moving sides, we isolate reductions
that carry the entire comparison with the optimizer.

\begin{proposition}[Transport]\label{prop:lift}
Consecutive parallel expansion and positive duality transport a unique
optimizer and its coefficient in $[0,1]$. The same holds for series
expansion by duality. Both $Z$ and $F$ transform by the same factors,
so each operation preserves $D$ at the effective weights.
\end{proposition}

\subsection{Parallel expansion}
Replace a nonloop $a$ by a consecutive block $J$ of parallel copies. A cyclic rotation uses sign $(-1)^{k-1}$ on the column that passes the cut. The reduced conductance is $w_a=\sum_{j\in J}w_j$. On label spaces embed $e_a$ as $\sum_{j\in J}\sqrt{w_j/w_a}\,e_j$ and fix the other labels. Write $U$ also for the induced exterior isometry. For a unit expanded vector $p$, write $U^\mathsf{T}p=tq$ with $\|q\|=1$ when $t>0$.

On the cell the block columns are proportional with positive coefficients. Projection takes a positive linear combination of them, producing exactly the reduced support. If $p$ is on the boundary and $t>0$, continuity of normalization along interior approximants places $q$ in the old closure. Conversely $U$ takes each reduced interior point into the expanded cell and therefore lifts its closure. These arguments include zero individual columns and a completely lost block.

\textbf{Support convention.} Restrict the objective vectors to bases and pad by zeros. Then the new vector equals $U$ applied to the old one, coordinate by coordinate. An unmasked all-subsets vector would have extra entries on subsets containing several copies. Those entries pair to zero on the entire closure. The norm squared of the objective is $Z$, so $Z$ is unchanged. The new squared score is $t^2\scor_{\rm old}(q)$. Thus $F$ is unchanged and $Uu$ maximizes. Equality at the maximum requires $t=1$ and a reduced optimizer. Equality in orthogonal projection gives $p=Uq$, proving uniqueness when the original optimizer is unique. For $C\in[0,1]$ the exact identity is
\[
\begin{aligned}
1-\scor_{\rm new}(p)/F-C(1-\ov(p,Uu))
 &=(1-C)(1-t^2)\\
 &\quad+t^2\big[1-\scor_{\rm old}(q)/F-C(1-\ov(q,u))\big].
\end{aligned}
\]
Omit the second term if $t=0$. In fact $t>0$ here since each supported coordinate projects with a positive coefficient. Every old witness lifts with $t=1$, preserving the best constant if the old sharp coefficient lies in $[0,1]$ and the seed is nontrivial. A singleton seed can start with $C=1$ because its normalized score equals overlap. This equality persists under expansion and $C=1$ is sharp once the cell has positive dimension. For $C<1$ equality requires $t=1$, hence $p$ is an isometric lift of an equality point.

\subsection{Positive duality and series expansion}
Orthogonal complementation followed by alternating column signs cancels
the shuffle signs up to one overall orientation. This map permutes the
ordered coordinates by complementation and preserves overlap. For
$V=Z$ or $F$, writing $w^{-1}$ componentwise,
\[
 V_{M^*}(w)=\left(\prod_iw_i\right)V_M(w^{-1}).
\]
Indeed, a complementary basis carries exactly the indicated squared
weight factor. The identity for $F$ holds already for each corresponding
pair of squared scores. This proves exact transport in both directions
and gives the dual bound $2/(q-k+1)$ in Theorem~\ref{thm:uniform}.

A consecutive series block replacing a noncoloop is obtained by
parallel expansion in the positive dual followed by duality again.
The pullback at the original label and the multiplier are
\[
 w_a=\left(\sum_{j\in J} w_j^{-1}\right)^{-1},
 \qquad V_{\rm expanded}(w)=
 \frac{\prod_{j\in J}w_j}{w_a}\,V_{\rm reduced}.
\]
The isometric optimizer lift is the conjugate of $U$ under the two
complement maps. Deleting a loop leaves both values unchanged.
Contracting a coloop removes its weight factor from both.
In ranks zero and full rank the only unit vector has one coordinate.
These observations complete Proposition~\ref{prop:lift}.

\subsection{When the partition bound is exact}\label{sec:clean}
Cauchy--Schwarz gives $F\le Z$, with equality precisely when the unit
objective vector is feasible. Every basis coordinate of that vector is
positive, so feasibility puts it in the cell itself. Scaling the columns
by $w_i^{-1/2}$ and renormalizing proves equivalence with realizability
of the all-ones support vector. Scaling back proves equality at every
positive weighting in that case. All admissible reduction orders give
the same values and, when the optimizer is unique, the same lifted plane.
The laws are matroid identities on the ordered cells described above.
In the graphic case the $w_i$ play the role of conductances.

\begin{corollary}[Clean cells]\label{cor:clean}
For a positroid in its given order the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $F=Z$ at one positive weighting, hence at all positive weightings.
\item The cell is clean in the terminology of \cite{boundary}, meaning
that the all-ones support vector is realizable up to scale.
\item The matroid is binary, equivalently regular or graphic.
\end{enumerate}
In this case the normalized score equals the squared overlap with the
unique maximizing vector at every plane in the closure.
\end{corollary}
\begin{proof}
It remains to identify the supports in (ii). Choose one basis of a clean
representation and use row operations to make its submatrix the identity.
Cramer's rule gives entries in $\{0,1,-1\}$, and the maximal minors are
zero or one. Reduction modulo two preserves precisely the same bases.

Conversely, for a positroid the binary, regular and graphic classes
coincide \cite[Corollary 4.1]{QR}. A graphic positroid has a representation
with nonnegative maximal minors obtained by deleting rows from an oriented
incidence matrix \cite[Theorem 5.2]{QR}. Every square minor of that matrix
is zero or a signed unit. Expand along a column with at most one nonzero
entry, or use the zero sum of the rows when every column contains opposite units.
Thus the representation realizes the all-ones support vector.
In the equality case the unit objective is $u$ itself, giving the asserted
identity.
\end{proof}

The order hypothesis matters. An abstract graphic representation need
not have nonnegative ordered minors in an arbitrary order. For a connected
graph $Z$ is the spanning-tree polynomial. For a general positroid it
is the basis polynomial. A positive deficit must start outside the clean
class and survives the reductions of Proposition~\ref{prop:lift}.

\subsection{Two mixed constructions}\label{sec:mixed}
Start with $U_{2,q}$ for $q=4$ or $5$, double label 1, take the positive
dual, and triple the third label of the resulting list. The new bases
have size $q-1$, meet $\{1,2\}$ and use at most one of $\{3,4,5\}$.
These conditions suffice by reversing the three operations. At unit
weights the triple collapses to $3$, duality contributes a multiplier
$3$, and the double adds to $2$. The reduced list is
$(2,1/3,1,\ldots,1)$. The squared pair values $z_+>z_-$ have sum and
product given by the second and fourth elementary sums in this list.
\begin{center}
\begin{tabular}{@{}lrrcc@{}}
\toprule
Cell & Bases & Multiplier & Reduced $z_\pm$ & $F$\\
\midrule
$\Gr(3,7)$ & 19 & 3 & $(19\pm\sqrt{337})/6$ & $(19+\sqrt{337})/2$\\
$\Gr(4,8)$ & 32 & 3 & $(16\pm\sqrt{217})/3$ & $16+\sqrt{217}$\\
\bottomrule
\end{tabular}
\end{center}
Both have $C_*=1-\sqrt{z_-/z_+}$. With eight external weights
$(a,b,c,d,e,f,g,h)$ put $j=c+d+e$. The reduced list becomes
$(1/a+1/b,1/j,1/f,1/g,1/h)$ and the multiplier becomes $abjfgh$.
Omit the last entry and its factor for seven labels.
For example the seven-label support excludes $367$ even though each of
its pairs extends to a basis. A description by a single parallel
partition of a uniform cell would miss this obstruction.

One can also combine the first two labels in series and collapse the
triple directly. The remaining uniform matroid $U_{q-2,q}$ has first
conductance $ab/(a+b)$ and second conductance $j$.
The series factor is $a+b$. Omitting it would give $Z=19/2$ and $16$
in place of $19$ and $32$ at unit weights.

\section{Which cuts respect the order?}\label{sec:order}
For the estimate on a given tree it suffices to use an ordered construction
in which every substitution replaces a marker by a consecutive interval.
We explain why such a construction is available in the setting of
Theorem~\ref{thm:tree}.

Connected components form a noncrossing partition
\cite[Theorem 7.6]{ARW}. Split off an innermost interval component and
repeat. Indeed the ranks of the two coordinate projections sum to the
full rank, so each plane splits as a direct sum. With an interval first,
unit vectors factor by exterior product with no variable shuffle sign.
Both heights and overlaps multiply. It remains to study one component.

Suppose the component is connected, nonuniform and 2-level. Its basis
polytope has dimension $n-1$, since basis exchanges span coordinate
differences within each component. There is a facet beyond the coordinate
bounds, as otherwise the polytope would be the full hypersimplex.
By the interval inequalities of \cite[Proposition 5.6]{ARW} such a facet
has equation $\sum_{i\in A}z_i=r$ for a cyclic interval $A$ of rank $r$.
Let $B$ be its complement of rank $s$. Both parts have at least two labels.
The maximum and minimum number of selected labels from $A$ are $r$
and $k-s$. Basis exchanges realize every intermediate integer, so the
two levels give $r+s=k+1$.

The two column spans meet in one line. Add a column in this line as a
marker, last on $A$ and first on $B$. On each side it is neither loop nor
coloop. The resulting matroids are minors. To realize the $A$ side,
contract $s-1$ columns of $B$ independent modulo the line, retain a
column completing a basis of the $B$ span as marker, and delete the rest.
Contraction preserves the induced positroid order by absorbing the
ordering sign in column signs. Faces inherit 2-levelness by restricting
supporting facets. Both smaller matroids are connected, since any
component missing the marker would split off from the original matroid.
Write $D_i$ for bases avoiding the marker, $C_i$ for bases using it with
the marker removed. A basis of one span must be completed by a basis
modulo the line on the other, giving exactly the two types
\begin{equation}\label{eq:types}
 D_A\sqcup C_B,\qquad C_A\sqcup D_B .
\end{equation}
Figure~\ref{fig:sectors} shows both sectors for a six-label cut. Induction gives the required tree. Replacing a marker by the opposite
interval recovers the cyclic order, so either side of every edge is a
cyclic interval in the full order. Each full basis corresponds to a
unique consistent choice of vertex bases. Exactly one endpoint of each
edge uses its marker, determined by whether the selected ordinary labels
on its side number the side rank minus one or the full side rank.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.50cm,y=.52cm,font=\small\sffamily]
 \node[anchor=east,text=slate] at (-1,2.25) {Sector};
 \node[text=sea] at (2.55,2.25) {Block $A$};
 \node[text=rust] at (12.05,2.25) {Block $B$};
 \node[anchor=west,text=slate] at (16.7,2.25) {Basis};
 \foreach \y/\leftlabel/\rightlabel/\result in {0/D_A/C_B/125,-2.35/C_A/D_B/246} {
   \node[anchor=east] at (-1,\y) {$\leftlabel\sqcup\rightlabel$};
   \draw[sea!45,rounded corners=4pt] (-.78,\y-.79) rectangle (5.79,\y+.79);
   \draw[rust!45,rounded corners=4pt] (8.94,\y-.79) rectangle (15.51,\y+.79);
   \draw[slate,densely dashed] (6.38,\y)--(8.35,\y);
   \foreach \x/\lab in {0/1,1.65/2,3.3/3,4.95/e,9.78/e,11.43/4,13.08/5,14.73/6}{
     \node[draw=slate!70,text=slate,circle,inner sep=.5pt,minimum size=15pt] at (\x,\y) {$\lab$};}
   \node[anchor=west] at (16.7,\y) {$\result$};}
 \foreach \x/\y/\lab in {0/0/1,1.65/0/2,1.65/-2.35/2,4.95/-2.35/e}
   \node[fill=sea,text=white,circle,inner sep=.5pt,minimum size=15pt] at (\x,\y) {$\lab$};
 \foreach \x/\y/\lab in {9.78/0/e,13.08/0/5,11.43/-2.35/4,14.73/-2.35/6}
   \node[fill=rust,text=white,circle,inner sep=.5pt,minimum size=15pt] at (\x,\y) {$\lab$};
\end{tikzpicture}
\caption{One basis in each sector of $U_{2,4}\oplus_2 U_{2,4}$.
Filled circles show the two selected bases before gluing. Exactly one
uses $e$. Removing the markers leaves three ordinary labels.
Each sector contributes $\binom32\binom31=9$ bases.}\label{fig:sectors}
\end{figure}

\section{Optimal flags and their curvature}\label{sec:flags}
Here we give the balance argument for the nonnegative closure. Write $X_i=\log w_i$, $\Phi(X)=\log F$ and
$\pi=\nabla\Phi$. We establish uniqueness, interior attainment,
analyticity and the curvature bound
\begin{equation}\label{eq:curvature}
 0\preceq H:=\nabla^2\Phi\preceq\diag(\pi)
\end{equation}
together by induction. The lower bound follows throughout from convexity,
since $\Phi$ is a supremum of twice log sums of exponentials.

\subsection{The initial curvature}
The angle roots in \eqref{eq:value} are simple and analytic. For one
root let $z=\log x_j$, $\theta_i=\arctan(e^{X_i-z})$ and normalize
$\sin\theta_i\cos\theta_i$ to positive weights $\lambda_i$ of sum one.
Along a line of velocity $v$ the angle equation gives
\[
 \dot z=\lambda\cdot v,\qquad
 \ddot z=\sum_i\lambda_i\cos(2\theta_i)(v_i-\dot z)^2
       \le\sum_i\lambda_i v_i^2 .
\]
The log-sum term satisfies the same bound with its own gradient by
the variance formula. Summing gives \eqref{eq:curvature} for uniform
matroids. Direct sums add the log maxima.

\subsection{The two sectors of a cut}
On side $A$ take nested planes of ranks $r-1,r$ on its ordinary labels,
with unit wedges $c_A,d_A$ of supports $C_A,D_A$. Define $c_B,d_B$
similarly, with ranks $s-1,s$. A zero-dimensional wedge is the unit
scalar. A side with its marker $e$ has a representation
$\alpha d_A+\beta c_A\wedge e$ with $\alpha,\beta>0$ and
$\alpha^2+\beta^2=1$. On $B$ put $e$ first. The combined plane is
\begin{equation}\label{eq:glue}
 p=\sqrt{1-q}\,d_A\otimes c_B+\sqrt q\,c_A\otimes d_B,\qquad 0<q<1.
\end{equation}
Here tensors are ordered exterior products on the two blocks. Factoring
out the smaller wedges proves simplicity. Conversely, a frame of any
exact-support plane has $r-1$ pure vectors on $A$, $s-1$ on $B$, and
one vector between these groups with nonzero components on both sides.
This follows from the ranks of the coordinate projections. Expanding
that vector gives \eqref{eq:glue}. Each sector has product coordinates
on its Cartesian support. Orient the smaller wedges and the two parts
of the middle vector so that the factors are positive. The marked-side
representation follows by the same projection and intersection argument.

Take the closure of the positive flags on each side and allow the endpoint
coefficients. The resulting compact image is exactly the ordinary closure,
by approximation of each factor and continuity. This avoids division by a
vanishing sector norm. For each side let $a_i,b_i$ be the squared weighted
heights of $d_i,c_i$ using ordinary weights alone. With log marker weight
$x$, let $f_i(x)$ be the side log maximum. Maximizing over the two
coefficients by Cauchy--Schwarz gives
\begin{equation}\label{eq:side}
 \exp f_i(x)=\max_{\rm flags}(a_i+e^x b_i),\qquad
 F=\max_{\rm flags}(a_A b_B+b_A a_B).
\end{equation}

\subsection{Balancing the sectors}\label{sec:balance}
Suppress the side index. At a maximizing flag the touching function
$\log(a+e^x b)$ gives
\[
 z=f'(x)=\frac{e^x b}{a+e^x b},\qquad f''(x)\ge z(1-z)>0
\]
by interior attainment on the smaller side. For rank $j$, homogeneity
gives $H\bfone=0$ and $\sum\pi_i=j$. Apply \eqref{eq:curvature} to
$v-c\bfone$ and minimize in $c$. Thus
$H\preceq\diag(\pi)-\pi\pi^{\mathsf T}/j$. In the marker coordinate,
\begin{equation}\label{eq:strict}
 f''(x)\le z(1-z/j)<z,\qquad
 f''(x)\le(1-z)(1-(1-z)/j')<1-z,
\end{equation}
where $j'$ is the corank. The second bound follows by positive duality
and the same induction on size, since duality negates log weights and
adds a linear function. Both ranks are positive. Equation~\eqref{eq:side}
bounds $f$ at $-\infty$ and $f(x)-x$ at $+\infty$, so $f'$ ranges over
$(0,1)$.

Write $\hh(z)=-z\log z-(1-z)\log(1-z)$ and put
\[
 G(z)=\inf_x(f(x)-zx)
 =\hh(z)+\max_{\rm flags}\big[(1-z)\log a+z\log b\big].
\]
The two-term entropy inequality gives one direction. For $0<z<1$ the
unique inverse $x(z)$ of $f'$ and its optimizing flag give equality,
and any equality flag must optimize at this $x$. Endpoints follow
from \eqref{eq:side} by taking limits. The finite concave infimum is
upper semicontinuous, hence continuous also at the endpoints by comparison
with a chord. Now expand the log of the second maximum in
\eqref{eq:side}, assigning probability $z$ to $b_A a_B$. It gives
\begin{equation}\label{eq:balance}
 \log F=\max_{0\le z\le1} J(z),\qquad
 J(z)=G_A(z)+G_B(1-z)-\hh(z).
\end{equation}
For $x=x_A(z)$, $y=x_B(1-z)$ and $h_A=f_A''(x)$, $h_B=f_B''(y)$,
\[
 J'=-x+y+\log\frac{z}{1-z},\qquad
 J''=-\frac1{h_A}-\frac1{h_B}+\frac1{z(1-z)}<0 .
\]
The sign follows from \eqref{eq:strict}. At zero, $x'(z)>1/z$ implies
$x(z)\le\log z+\mathrm{const}$ for $z\le1/2$, while $y\to+\infty$.
Thus $J'\to+\infty$. Exchanging sides gives $J'\to-\infty$ at one.
There is a unique interior balance $m$.

At $m$, take the optimizing side flags at $x,y$. Equality in the entropy
calculation and the coefficient maximization fixes these flags by side
uniqueness and gives $q=m$ in \eqref{eq:glue}. All allowed coordinates
are positive. This yields uniqueness on the closure. Equating odds gives
\begin{equation}\label{eq:pullback}
 \frac{m}{1-m}=\frac{b_A^*a_B^*}{a_A^*b_B^*}
  =\frac{e^xb_A^*}{a_A^*},\qquad
 e^x=a_B^*/b_B^*,\qquad e^y=a_A^*/b_A^* .
\end{equation}
Stars denote the optimizing flags. Freezing the $B$ flags and tensoring
the two $A$ sectors with them embeds the marked $A$ coordinates
isometrically. The height pulls back to the side height times
$\sqrt{b_B^*}$ by \eqref{eq:pullback}. It sends the optimum to the
optimum. The same holds with the roles reversed. Iteration lifts every
vertex competitor with its entire deficit ratio, proving the upper bound
of \eqref{eq:edges}.

\subsection{Closing the induction}
The inverse slope equations and $J'(m)=0$ have nonzero derivatives in
the solved variables. The implicit function theorem gives analytic
dependence on the external log weights. Let their velocities be $v_A,v_B$
along a line and let $\dot m=\eta$. For a side Hessian $H_i$, marker last,
write $Q_i(v,t)=(v,t)^{\mathsf T}H_i(v,t)$. Differentiating
\eqref{eq:balance} twice gives
\begin{align*}
 \ddot\Phi={}&\min_t\{Q_A(v_A,t)-2\eta t\}
           +\min_t\{Q_B(v_B,t)+2\eta t\}
           +\frac{\eta^2}{m(1-m)} .
\end{align*}
Indeed, $J'(m)=0$ removes the $\ddot m$ term. The differentiated side
equations prescribe the marker components of $H_i(v_i,t)$ as $\eta$
and $-\eta$, precisely the two minimizing conditions since the marker
curvatures are positive. Use the trial velocities $\eta/m$ and
$-\eta/(1-m)$ in these minima. The side bounds \eqref{eq:curvature}
give marker terms $-\eta^2/m$ and $-\eta^2/(1-m)$ cancelling the last
term. External gradients are the side gradients by stationarity, giving
\eqref{eq:curvature} for the combined problem. This closes the induction.

\section{A loss estimate at every cut}\label{sec:kl}
Work in the open cell until the final continuity step. In
\eqref{eq:glue} write
\[
 Q_I=p_I^2,\qquad T_I=\frac{\sqrt{w_I}\,p_I}{\sqrt{\scor(p)}},\qquad
 L=\log(F/\scor(p)).
\]
The second sector has mass $q$ under $Q$ and $t$ under $T$.
At the optimum these masses both equal $m$.
For $z,q\in(0,1)$ use the binary relative entropy
$\KL(z\|q)=z\log(z/q)+(1-z)\log((1-z)/(1-q))$.

\begin{lemma}[Cost of changing the balance]\label{lem:kl}
At every edge in the full tree of rank $k$,
\begin{equation}\label{eq:cost}
 L\ge\KL(t\|q)+\frac{1}{\beta_k}\KL(t\|m).
\end{equation}
\end{lemma}
\begin{proof}
The two height terms are $\sqrt{(1-q)a_A b_B}$ and $\sqrt{q b_A a_B}$. Their normalized second term is $t$. Expanding twice the log of their sum gives
\[
 \log\scor(p)=\hh(t)-\KL(t\|q)
 +(1-t)\log(a_A b_B)+t\log(b_A a_B)\le J(t)-\KL(t\|q).
\]
Thus $L\ge\KL(t\|q)+J(m)-J(t)$. The second difference also controls a relative entropy, with a coefficient uniform up to both endpoints. This is the step that makes a global tree estimate possible.

Evaluate both side curvatures at the inverse marker slopes for $z,1-z$.
By \eqref{eq:strict},
\[
 h_A\le z(1-z/r),\qquad h_B\le(1-z)(1-(1-z)/s),
 \qquad h_A,h_B\le\min(z,1-z).
\]
Since $-J''=1/h_A+1/h_B-1/[z(1-z)]$, the first two bounds imply
\[
 -z(1-z)J''(z)\ge z(1-z)\left(\frac1{r-z}+\frac1{s-1+z}\right)
 \ge\frac{4z(1-z)}k .
\]
The last curvature bound gives $-z(1-z)J''(z)\ge |1-2z|$.
For $b=|1-2z|$, the maximum of $b$ and $(1-b^2)/k$ is minimized
at their intersection $(\sqrt{k^2+4}-k)/2=1/\beta_k$.
Integrate twice from $m$ using $J'(m)=0$ and
$\partial_z^2\KL(z\|m)=1/[z(1-z)]$. This gives \eqref{eq:cost}.
Here $k$ refers to the full component, because we can start the
decomposition at any edge with the two whole subtrees as its sides.
\end{proof}

\subsection{Consistent marginals}\label{sec:marginals}
At a cut, the marginal of $Q$ on each side is the coordinatewise square of the unit vector with the same two flags and its actual sector probabilities, $q$ on the $A$ marker and $1-q$ on the $B$ marker. The flag description gives a feasible positive plane on that side. The two sides are conditionally independent given the sector because its coordinates are products. Iterating gives the same marginals in any order by the unique basis correspondence. For $Q_*=u^2$ they are the optimizing side distributions by the reconstruction formula. The effective weights are passed down at those optima. Any further cut reads its optimal sector mass from the same $Q_*$ and its observed masses from the original $Q,T$ by marginalization. In particular \eqref{eq:cost} applies to those masses even deep in the tree.

There is a small point about the vertex weights. At the optimum the
gradient of $\Phi$ consists of the label inclusion probabilities under
$T_*$. Indeed the linear variation with the optimizer fixed gives a
touching differentiable lower bound. Normalized column scaling of the
plane in either direction gives the same probabilities under $Q_*$.
On a uniform vertex they determine the log weights modulo a common
constant. To see this, fix the optimizer at $X$ and keep it as a
competitor along $X+sv$. Twice the log of its height has second
derivative at zero equal to
$\tfrac12\operatorname{Var}_{T_*}(\sum_{i\in I}v_i)$.
It touches $\Phi$ from below, so this is a lower bound on the curvature
of $\Phi$. For a uniform vertex of positive rank and corank the variance
is strictly positive unless all $v_i$ are equal, by single exchanges.
Integrating along a segment proves the asserted injectivity.
Consequently the relative weights and normalized loss at a given
vertex are independent of the order of splitting.

\section{Adding the losses over a tree}\label{sec:add}
For any intermediate node in the splitting process let $P$ be the marginal of the original tilted law $T$. Retain $Q$ for the corresponding squared law and use the inherited weights. Define, with $H(P)$ the Shannon entropy,
\[
 \mathcal E(P)=\log F-\mathbb E_P\log(w_I Q_I)-2H(P).
\]
It equals the node's log score loss plus twice the relative entropy from $P$ to the node's tilted law $\sqrt{w_I Q_I/\scor}$, by substitution. At the root it equals $L$ exactly. Using the marginals $P$ matters because a child's own tilt need not equal that marginal.

\subsection{Splitting the entropy}
Let $t,q,m$ refer to the second sector as above. The logarithmic normalizers satisfy
$\log F_A+\log F_B-\log F=x-\log m=y-\log(1-m)$ by $J(m)$ and stationarity. The two marker log weights contribute $tx+(1-t)y$ in expectation. The product of the child $Q$ masses equals the combined mass times its sector probability, and $H(P_A)+H(P_B)\ge H(P)+\hh(t)$ by conditional entropy subadditivity. Indeed the child bases determine the full basis, and both reveal the common sector. Conditioning on that sector proves the entropy inequality. Combining the four contributions gives the following bound for the extra energy at a split.
\[
 \mathcal E_A(P_A)+\mathcal E_B(P_B)-\mathcal E(P)
 \le\KL(t\|m)+\KL(t\|q)\le\beta_k L .
\]
Indeed, after cancelling marker terms, the upper bound is
$-t\log(mq)-(1-t)\log((1-m)(1-q))-2\hh(t)$, which gives the two divergences. The second inequality uses \eqref{eq:cost} on the original tree. Telescoping bounds the sum of vertex log losses $L_v$ by $\kappa L$, $\kappa=1+\beta_k E$.

\subsection{Comparing overlaps} Write $c,c_A,c_B$ for the nonnegative overlaps before squaring. Within each sector the conditional overlap for the combined plane is the product of the two child conditional overlaps, hence at least their sum minus one. Weight the sectors by $\sqrt{qm}$ and $\sqrt{(1-q)(1-m)}$, whose sum is at most one. Thus $c\ge c_A+c_B-1$, implying
$1-c^2\le(1-c_A^2)+(1-c_B^2)$ by squaring if the right side of the first inequality is positive, and trivially otherwise. With $N=E+1$ vertices, concavity and $\kappa\ge N$ give
\[
 (\min C_v)(1-c^2)\le \sum_v(1-e^{-L_v})
 \le N(1-e^{-\kappa L/N})\le\kappa(1-e^{-L}).
\]
This is the lower bound of \eqref{eq:edges}. Continuity extends it to the whole closure without taking logarithms at a lost sector.

\subsection{An obstruction in growing rank} Glue two identical $U_{j,2j}$ with unit weights, $j\ge2$. The marker mass is $1/2$ by cyclic symmetry of the unique top wedge and the sum of its inclusion probabilities. Thus the balanced marker weights are both one. The isometric lift in Section~\ref{sec:balance} and the equal-weight formula give
\[
 C_*\le 1-\frac{\cot((j+1)\pi/(4j))}{\cot((j-1)\pi/(4j))}
 =\frac{2\sin(\pi/(2j))}{1+\sin(\pi/(2j))}\longrightarrow 0 .
\]
Even for one genuine cut, a positive lower bound requires some restriction such as bounded rank.

\subsection{A bound depending only on rank and corank}\label{sec:rank}
\parthead{Simplify the tree}
A rank-one leaf is a consecutive parallel expansion. Absorb it into the neighboring marker by adding conductances, which preserves any coefficient in $[0,1]$ by the transport identity. Two adjacent rank-one vertices merge to one of rank one by the two-sector rule. Repeat to exhaustion. For $k\ge2$ the remaining tree satisfies
\[
 \sum_v(r_v-1)=k-1,\qquad E\le2(k-2),
\]
where $r_v$ denotes vertex rank. Indeed each edge gluing subtracts one rank. There are at most $k-1$ vertices of rank at least two. Each rank-one vertex has degree at least two, and none are adjacent. Counting their incident edges therefore bounds their number by the number of higher-rank vertices minus one.

\parthead{Isolate one vertex}
For an incident edge at $v$ let $s$ be the rank of the entire subtree opposite $v$, including its marker. The extra energy at this split is at most $4sL$. To see this, use the curvature argument of Lemma~\ref{lem:kl}, retaining just the second fraction. We have
\[
 -z(1-z)J''(z)\ge\max\left\{|1-2z|,\frac{z(1-z)}{s-1+z}\right\}\ge\frac1{4s}.
\]
Indeed when $b=|1-2z|\le1/(4s)$, we have $sb^2\le1/(16s)<1-z$, so $4sz(1-z)\ge s-1+z$. Integration gives \eqref{eq:cost} with $4s$ in place of $\beta_k$, and the split estimate follows.

Split off just the subtrees incident to $v$. Every detached energy is nonnegative, and the remaining $Q$ and optimal $Q_*$ are the same vertex marginals as before. The optimal squared marginals give the same inclusion probabilities and hence the same relative vertex weights by Section~\ref{sec:marginals}. Thus the local log loss $L_v$ is unchanged. Each opposite subtree contains a leaf of rank at least two, so $s\ge2$. Summing $s-1$ over these subtrees gives $k-r_v$. Consequently
\[
 L_v\le\left(1+4\sum_{e\sim v}s_e\right)L\le[1+8(k-r_v)]L .
\]

\parthead{Combine the two estimates}
Write $\delta_v=1-e^{-L_v}$ and $\delta=1-e^{-L}$. By the overlap estimate above and $\beta_k<k+1$, $\sum_v\delta_v\le[1+(k+1)E]\delta$. By the uniform theorem $1/C_v\le1+(r_v-1)/2$. Use the individual estimate only on this excess, where $r_v\ge2$. Since $1-e^{-aL}\le a\delta$ for $a\ge1$,
\[
 \begin{aligned}
 1-c^2&\le\sum_v \delta_v+\tfrac12\sum_v(r_v-1)\delta_v\\
 &\le\big[1+2(k+1)(k-2)+\tfrac{k-1}{2}(1+8(k-2))\big]\delta .
 \end{aligned}
\]
The bracket equals $(k+1+4(3k-1)(k-2))/2$. Direct sums multiply both normalized scores and squared overlaps. They preserve the minimum coefficient since $\prod_i(1-C+C c_i^2)\le1-C+C\prod_i c_i^2$ for $0\le C\le1$, by induction. Use duality per component, omit loops and coloops, and observe that every smaller component rank after dualizing is at most $d$. Rank one gives an identity by a dot product.
The denominator in \eqref{eq:tree} increases for integers $d\ge2$.
Continuity at the boundary now completes Theorem~\ref{thm:tree}.

\section{A coupled variation below two thirds}\label{sec:witness}
\begin{proposition}\label{prop:counter}
For the ordered 2-sum of two copies of $U_{2,6}$ at unit external
weights, the coefficient is strictly smaller than $2/3$ and strictly
smaller than both induced vertex coefficients.
\end{proposition}
Take the ordered 2-sum of two copies of $U_{2,6}$ on adjacent groups of five ordinary labels, all ordinary conductances one. The combined matroid has rank three and all triples meeting both groups. Its $100$ bases have neither a parallel nor a series pair. Every pair extends to a basis, and each can also be avoided. The positive realization below verifies the order.

\parthead{The balanced child}
Use the marker last on the left and first on the right, by a signed cyclic shift. On each child give the marker conductance $w$ and the five ordinary labels unit conductance. Write $A$ for the weighted skew sign matrix. Its squared pair values $z_1>z_2>z_3>0$ solve
\[
 g(z,w)=z^3-(10+5w)z^2+(5+10w)z-w=0.
\]
This is the principal Pfaffian expansion. Let $\mu_i$ be the squared norm of the projection of the marker vector onto pair plane $i$. Then
\[
 \mu_i=\frac{w}{z_i}\frac{\dd z_i}{\dd w}
 =\frac{w(5z_i^2-10z_i+1)}{z_i g_z(z_i,w)}.
\]
Indeed under log marker scaling $A'=(E A+A E)/2$ for marker projection $E$. Differentiating the simple eigenvalue $\sqrt{z_i}$ of the Hermitian matrix $iA$ pairs this derivative with a unit eigenvector, whose squared marker coordinate is $\mu_i/2$.

Choose $z_1$ at the root in $(18.14243,18.14245)$ of
\[
 5z^4-100z^3+174z^2-100z+5=0,\qquad
 w=\frac{z_1(z_1^2-10z_1+5)}{5z_1^2-10z_1+1}.
\]
Substitution gives $\mu_1=1/2$. The quartic changes from negative to positive and increases on that interval. Substituting interval endpoints gives $1.8909<w<1.891$. The signs of $g$ at $0,1.2271,1.2273$ are $-,+,-$ throughout this bracket, locating the other roots. In particular
\[
 \rho=\sqrt{z_2/z_1}>0.26,\qquad 0.59<\ell=2\mu_2<0.60 .
\]
The bounds follow directly from the displayed rational expressions. Symmetry and strict concavity of $J$ force $m=1/2$. The chosen conductance realizes that mass on both children, so gluing their top wedges gives the combined optimizer.

\parthead{A variation on each child}
Choose oriented orthonormal pairs $u_i,v_i$ with $Av_i=\sqrt{z_i}u_i$, $v_i$ the normalized projection of the marker vector. Then $u_i$ has zero marker coordinate. On the left take
$W(t)=(u_1+t u_2)\wedge(v_1+t v_2)$, on the right take $W(-t)$. Positive signs persist for small $t$. Glue the two products with complementary marker status, then normalize the resulting wedge. This is simple by the flag construction, and all its allowed minors are positive.

\subsection{Exact evaluation of the coupled variation}
Set $\lambda=\sqrt\ell$ and $x=t^2$. For a child let sector 1 use its marker, sector 0 avoid it. In each sector compute squared norm, weighted height divided by $\sqrt{z_1}$, and inner product with the corresponding sector of $W(0)$. The entries below are for the unnormalized $W(t)$.
\begin{center}
\renewcommand{\arraystretch}{1.6}
\begin{tabular}{@{}lcc@{}}
\toprule
Quantity & Sector 1 & Sum of sectors\\
\midrule
Squared norm & $(1+x)(1+\lambda t)^2/2$ & $(1+x)^2$\\
Height ratio & $(1+\lambda t)(1+\rho\lambda t)/2$ & $1+\rho x$\\
Inner product & $(1+\lambda t)/2$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
The marker part of $W(t)$ has ordinary vector $(u_1+t u_2)(1+\lambda t)/\sqrt2$ up to the common exterior ordering sign. Pairing with the marker column of $A$ gives the middle row by orthogonality. This verifies the table.

For each row multiply sector 1 at $t$ by sector 0 at $-t$ and add the reversed product. Divide by the same sum at zero, namely $1/2$. The height product includes one common factor $\sqrt w$ which cancels. At zero this gives $F=z_1^2/(2w)$. In order the results are
\[
 \begin{aligned}
 N&=(1+x)^2[1+(2+4\ell)x+\ell(2-\ell)x^2],\\
 P&=1+[2\rho+(1+\rho)^2\ell]x+\rho^2\ell(2-\ell)x^2,\\
 B&=1+\ell x .
 \end{aligned}
\]
After normalization $\scor/F=P^2/N$ and $\ov=B^2/N$. Consequently
\[
 \lim_{t\to0}\frac{1-\scor/F}{1-\ov}
 =1-\rho\,\frac{2+(2+\rho)\ell}{2+\ell}
 <\frac23<1-\rho .
\]
The last inequality uses $z_2/z_1<1/9$. Thus the sharp child coefficient fails, as does the universal rank-two coefficient.

\parthead{A finite interior witness}
Take $t=10^{-4}$. The first pair wedge has some coordinate at least $1/\sqrt{15}$. Its positive eigenvector equation for $\wedge^2 A$, whose one-label exchange entries are at least one, gives every coordinate at least $1/(\sqrt{15}\,z_1^2)$ by paths of length at most two. This exceeds $2t+t^2$, a bound for the norm of the perturbation.

The coefficient of $x$ in $3P^2-2B^2-N$ is
$12\rho-4+(-2+12\rho+6\rho^2)\ell>0.02$.
For $0<x\le1$, the remaining terms are bounded below by $-32x^2$ by discarding the positive higher terms of $3P^2$ and using $0<\ell<1$. Hence $3P^2>2B^2+N$ at the stated $t$, exactly the strict violation. For scale, the limiting ratio is about $0.664600227$, the ratio at $10^{-4}$ is about $0.664600230$, and both child coefficients are about $0.739920552$. This proves Proposition~\ref{prop:counter}.

The variation uses just one additional singular pair on each side.
It does not minimize over all directions. The companion analysis
\cite{cuts} treats the full tangent problem and the global inequality,
giving a sharp coefficient near $0.648730196$ for this example.
No step above depends on that value. The optimal dependence of a
general tree bound on $d$ remains open.

\section{Cells without a uniform coefficient}\label{sec:none}
Let $\mathcal W^3$, $Q_6$ and $P_6$ be the rank-three matroids on six labels
whose three-point lines are $123,345,156$, then $123,345$, and $123$ alone. All
other triples are bases. The first is the six-label whirl. Set $C_*=0$ at a
weighting with more than one maximizer, and $C_*=1$ on a cell with a single
plane.

\begin{theorem}[Where a uniform coefficient exists]\label{thm:none}
For a positroid $M$ the infimum of $C_*$ over all positive weightings is
positive if and only if $M$ is 2-level. It is zero exactly when $M$ has a minor
isomorphic to $\mathcal W^3$, $Q_6$ or $P_6$.
\end{theorem}

The 2-level positroids are those without a minor $\mathcal W^3$, $Q_6$ or
$P_6$ \cite[Figure 1]{interior}, and Theorem~\ref{thm:tree} bounds $C_*$ below
on them. It remains to show that each of the three minors makes the infimum
zero. For $\mathcal W^3$ and $Q_6$ we choose weights at which two planes nearly
tie for the maximum. For $P_6$ the weights lead to a nearest-point problem whose
distance is flat to fourth order. A limit then treats larger positroids.

\subsection{Seven coordinates near one basis}
Write $z=\lambda p$ with $\lambda\ge0$ and $p\in\overline S_M$. Then
$z_{123}=z_{345}=0$. Besides $z_{234}$, the triples that differ from $234$
in one label give the seven coordinates
\begin{equation}\label{eq:exchange}
 \begin{gathered}
 (z_{134},z_{124},z_{346}),\qquad (z_{235},z_{236},z_{245}),\qquad z_{246},\\
 z_{246}\,z_{134}\,z_{235}=z_{124}\,z_{346}\,z_{235}
   +z_{236}\,z_{245}\,z_{134}+z_{234}^2\,z_{156} .
 \end{gathered}
\end{equation}
The relation is the expansion of $z_{156}$ in the exchange coordinates. It is
homogeneous, and its last term is nonnegative and vanishes on $\mathcal W^3$.

For $R\ge10$ put $\varepsilon=R^{-5}$ and choose square roots of the weights
\[
 (g_1,\ldots,g_6)=\left(\varepsilon R^2,\ \frac1R,\ 1,\ \frac R2,\
 2\varepsilon,\ \varepsilon R\right).
\]
Let $x_I=g_I/g_{234}$ on the bases. The scale of $x$ does not affect
$C_*$. In the order displayed above, $x_{234}=1$ and
\[
 (x_{134},x_{124},x_{346})=\varepsilon(R^3,R^2,R^2),\quad
 (x_{235},x_{236},x_{245})=\varepsilon(4/R,2,2),\quad
 x_{246}=\varepsilon R .
\]
Every other coordinate of $x$ is at most $2\varepsilon^2R^4$. Below $K$ is an
absolute constant that may change from line to line.

\subsection{Two planes at nearly the same distance}
For $b,c>0$ with $b+c=2$ let $z^{(b,c)}$ have $z_{234}=1$ and
\[
 (z_{134},z_{124},z_{346})=\varepsilon(R^3,R^2,R^2),\quad
 (z_{235},z_{236},z_{245})=\varepsilon(\sqrt{bc},b,c),\quad
 z_{246}=\varepsilon(R+\sqrt{bc}) .
\]
These numbers satisfy \eqref{eq:exchange} with $z_{156}=0$. The remaining minors are
polynomials in them with positive value, so $z^{(b,c)}$ spans a plane of the
cell of $\mathcal W^3$. A small increase of $z_{246}$ makes $z_{156}$ positive
and keeps the other signs, so the plane also lies in the closure of the cell
of $Q_6$. The minors with two or three exchanges are at most
$K\varepsilon^2R^4$. Since $\varepsilon^2R^8=R^{-2}$,
\[
 \frac{\|x-z^{(b,c)}\|^2}{\varepsilon^2}
 \le\left(\sqrt{bc}-\frac4R\right)^2+(b-2)^2+(c-2)^2+bc+\frac K{R^2}
 \le4+\frac KR .
\]
The last step uses $2bc+(b-2)^2+(c-2)^2=(b+c-2)^2+4$.

\subsection{No plane is much closer}
Let $z=\lambda p$ satisfy $\|x-z\|^2\le5\varepsilon^2$, so every coordinate of
$z$ is within $3\varepsilon$ of that of $x$. Write
$(z_{235},z_{236},z_{245})=\varepsilon(a,b,c)$ with $a,b,c\ge0$, all at most
$6$. The first block gives
\[
 \frac{z_{124}z_{346}}{z_{134}}
 =\varepsilon\,\frac{(R^2+O(1))^2}{R^3+O(1)}\ge\varepsilon\left(R-\frac KR\right).
\]
If $a=0$, then \eqref{eq:exchange} and $z_{134}>0$ force $bc=0$, and
$(b-2)^2+(c-2)^2\ge4$. If $a>0$, put $t=bc/a$. Then \eqref{eq:exchange} gives
$z_{246}\ge\varepsilon(R+t-K/R)$. The assumed bound on the distance limits
$t$ to at most $K$, so
\[
 \frac{\|x-z\|^2}{\varepsilon^2}\ \ge\
 a^2+t^2+(b-2)^2+(c-2)^2-\frac KR
 \ \ge\ 2bc+(b-2)^2+(c-2)^2-\frac KR\ \ge\ 4-\frac KR .
\]
Hence no multiple of a plane in $\overline S_M$ lies closer to $x$ than
$\varepsilon^2(4-K/R)$ in squared distance.

\subsection{The coefficient tends to zero}
For a nonnegative unit vector $p$ the least value of $\|x-\lambda p\|^2$ is
$\|x\|^2-\ip xp^2$. The maximum of $\ip xp^2$ is at least one, by the
coordinate plane $234$. Both planes $p_1,p_2$ through
$z^{(1,1)}$ and $z^{(8/5,2/5)}$ therefore satisfy
$1-\scor(p_i)/F\le K\varepsilon^2/R$.

The two unnormalized representatives agree at $234$ and differ by $3\varepsilon/5$ at $236$ and
$245$, and their norms are at most $2$. So
$1-\ov(p_1,p_2)\ge\varepsilon^2/50$. Let $u$ be any maximizer. The angle from
$u$ to one of the $p_i$ is at least half the angle between them. For that $i$,
$1-\ov(p_i,u)\ge\varepsilon^2/200$, and
\[
 C_*\ \le\ \frac{1-\scor(p_i)/F}{1-\ov(p_i,u)}\ \le\ \frac KR .
\]
So the infimum is zero for $\mathcal W^3$ and $Q_6$. In the scaled limit
every point with $b+c=2$ and $a^2=bc$ is a closest point.

\subsection{Weights for the cell with one line}\label{sec:psix}
Now let $M=P_6$. For $h\ge2$ put
\[
 \nu^2=1+h^{-4},\qquad N^2=\nu^2+4h^{-2},\qquad \Sigma^2=1-N^{-2},
\]
with positive roots, and for $\eta>0$ choose square roots of the weights
\[
 (g_1,\ldots,g_6)=\left(\frac{2\Sigma}{N}\,\eta,\ \frac h{\sqrt2},\
 \frac h{\sqrt2},\ h^2,\ 1,\ \eta\right).
\]
We let $\eta\to0$ first and $h\to\infty$ afterwards. Let $x_I=g_I$ on the bases.
At $\eta=0$ only the four triples from the labels $2,3,4,5$ remain. A form of
degree three in four variables is decomposable, so $x|_{\eta=0}$ is a multiple
$\Lambda p^0$ of one unit Pl\"ucker vector, with $\Lambda=h^4N/2$. Its plane
$V^0$ has the orthonormal basis
\[
 f_1=\frac{e_2+e_3}{\sqrt2},\qquad f_2=\frac{h^2e_4+e_5}{h^2\nu},\qquad
 f_3=\frac1N\left(\nu\,\frac{e_2-e_3}{\sqrt2}
   +\frac{2(h^2e_5-e_4)}{h^3\nu}\right),
\]
and a unit normal $n$ in the span of $e_2,\ldots,e_5$. Let $s_2=1/(h^2\nu)$ and $s_3=2/(h\nu N)$
be the coefficients of $e_5$ in $f_2,f_3$. Then $s_2^2+s_3^2=\Sigma^2$.

A plane near $V^0$ is spanned by $f_i+\alpha_ie_1+\beta_ie_6+\gamma_in$ for
$i=1,2,3$. Write $\zeta=(\alpha,\beta,\gamma)\in\R^9$ and replace
$\beta_2,\beta_3$ by the orthonormal coordinates
\[
 u=\frac{s_2\beta_3-s_3\beta_2}\Sigma,\qquad
 v=\frac{s_3\beta_3+s_2\beta_2}\Sigma .
\]
Let $P(\zeta)$ be the exterior product of the three vectors. Up to terms of
order $|\zeta|^2$ in the first line and $|\zeta|^3$ in the second,
\begin{equation}\label{eq:psixminors}
\begin{gathered}
 P_{123}=\frac{\nu}{N}\alpha_2,\qquad P_{145}=\frac2{hN}\alpha_1,\qquad
 P_{256}+P_{356}=\sqrt2\,\Sigma u,\\
 P_{156}=\Sigma\alpha_1u-s_2\alpha_3\beta_1+s_3\alpha_2\beta_1 .
\end{gathered}
\end{equation}
When $\alpha_2=0$ and $\gamma=0$ the formulas for $P_{123}$ and $P_{156}$ are
exact.

The coordinates of $x$ with one label in $\{1,6\}$ have order $\eta$, the
coordinates with both have order $\eta^2$, and the direction $n$ contributes nothing to first
order. Hence
\[
 \frac{\ip x{P(\zeta)}^2}{\Lambda^2\|P(\zeta)\|^2}
 =1+2\ip T\zeta-|\zeta|^2+O\bigl((\eta+|\zeta|)^3\bigr)
\]
for fixed $h$, where $T$ has $\gamma$-part zero. Put $m=4\eta/(h^3N^2)$. A
direct evaluation of $\ip x{P}$ gives
\begin{equation}\label{eq:psixtarget}
 T_{\alpha_1}=\frac{2\Sigma}Nm,\qquad T_u=\frac{\Sigma N}2m,\qquad
 T_{\beta_1}=m,\qquad T_{\alpha_3}=h^2\nu\Sigma\,m=\frac{\Sigma}{s_2}m,
\end{equation}
and $T_{\beta_2}=\eta\nu/(h^2N^2)$, $T_{\beta_3}=2\eta\nu/(hN)$.

\subsection{Planes in the closed cell}
Fix $0<c<1$ and let $z_c$ be the point with $\gamma=0$, $\alpha_2=0$ and
\[
 \alpha_1=cm,\quad u=cm,\quad \beta_1=c^2m,\quad
 \alpha_3=T_{\alpha_3},\quad v=T_v .
\]
Then $P_{123}=0$, and $P_{156}=\Sigma c^2m^2-s_2T_{\alpha_3}c^2m=0$. For large
$h$ all other coordinates of $P(z_c)$ are positive. To see this, note that
$\beta_2$ and $\beta_3$ differ from their targets by $O(\eta h^{-3})$ and
$O(\eta h^{-4})$, so they
exceed half of them. With $r=\nu/N<1$ and $\varrho=1/(\sqrt2\,\nu)$ the coordinates are
\[
\begin{aligned}
 P_{124},P_{134}&=\varrho(\alpha_3\mp r\alpha_1), &
 P_{125},P_{135}&=h^{-2}\varrho(\alpha_3\mp r\alpha_1), &
 P_{145}&=\tfrac2{hN}\alpha_1,\\
 P_{246},P_{346}&=\varrho(\beta_3\mp r\beta_1)+\tfrac{\sqrt2s_2}{hN}\beta_2, &
 P_{256},P_{356}&=\tfrac1{\sqrt2}(\Sigma u\mp s_2r\beta_1), &
 P_{456}&=\tfrac2{hN}\beta_1,\\
 P_{126},P_{136}&=\tfrac1{\sqrt2}\beta_2(\alpha_3\mp r\alpha_1), &
 P_{146}&=\tfrac1\nu(\alpha_1\beta_3-\alpha_3\beta_1)+\tfrac{2s_2}{hN}\alpha_1\beta_2, &
 P_{236}&=r\beta_2 ,
\end{aligned}
\]
together with the four positive coordinates of $p^0$. Here
$\alpha_3/\alpha_1=\Sigma/(s_2c)$, $\beta_3/\beta_1$, $\Sigma u/(s_2\beta_1)$ and
$\alpha_1\beta_3/(\alpha_3\beta_1)\ge N/(4\Sigma c)$ all tend to infinity with $h$. So the
plane of $P(z_c)$ lies in $\overline S_{P_6}$ for every $\eta>0$.

\subsection{A limit that is flat to fourth order}
Suppose that $C_*\ge\kappa>0$ at all weights. Fix $h$ and let $\zeta_\eta$ describe a
maximizer. The plane $V^0$ lies in the closed cell, and $p^0$ is the only
unit vector at which the limit of the objective has its maximum, so
$\zeta_\eta\to0$. The value at $\zeta=0$ then gives $|\zeta_\eta|=O(\eta)$. Pass to a
subsequence along which $\zeta_\eta/\eta$ converges, and let $z^*$ be the
limit multiplied by $\eta$. By \eqref{eq:psixminors} and the signs in the
closed cell,
\[
 \alpha_2=0,\qquad\alpha_1\ge0,\qquad u\ge0,\qquad
 \Sigma\alpha_1u\ge s_2\alpha_3\beta_1\qquad\text{at }z^* .
\]
For two planes near $V^0$ the squared overlap is
$1-|\zeta-\zeta'|^2+O((|\zeta|+|\zeta'|)^3)$. Comparing the maximizer with the planes of
$P(z_c)$ and letting $\eta\to0$ gives
\begin{equation}\label{eq:psixratio}
 0\le|z_c-T|^2-|z^*-T|^2,\qquad
 \kappa\,|z_c-z^*|^2\le|z_c-T|^2-|z^*-T|^2 .
\end{equation}
The coordinate $\alpha_2$ vanishes at both points and drops out. In units of
$m$ write
\[
 (c_1,c_2,c_4)=(\alpha_1,u,\beta_1)/m,\qquad
 \delta=(\alpha_3-T_{\alpha_3})/m,
\]
and let $\omega$ collect $(v-T_v)/m$ and $\gamma/m$. The other squared distance is
\[
 D=\left(c_1-\frac{2\Sigma}N\right)^2+\left(c_2-\frac{\Sigma N}2\right)^2
   +(c_4-1)^2+\delta^2+|\omega|^2 ,
\]
and since $s_2T_{\alpha_3}=\Sigma m$ the last constraint becomes
$c_1c_2\ge(1+s_2\delta/\Sigma)c_4$.

Let $h\to\infty$. Then $N\to1$, while $\Sigma$ and $s_2/\Sigma$ tend to
zero. The point $z_c$ has $(c_1,c_2,c_4)=(c,c,c^2)$ and
\[
 D(z_c)\longrightarrow2c^2+(1-c^2)^2=1+c^4 .
\]
By \eqref{eq:psixratio}, $D(z^*)\le D(z_c)$ for each fixed $c$ and large $h$, so
$\limsup D(z^*)\le1$. At a limit point of $z^*$ we have $c_1,c_2\ge0$ and
$c_4\le t=c_1c_2$. If $t>1$, then $D\ge2t>1$. If $t\le1$, then
\[
 D\ge2t+(1-t)^2+\delta^2+|\omega|^2=1+t^2+\delta^2+|\omega|^2 .
\]
Hence $t=0$, $c_4\le0$ and $c_1^2+c_2^2+(1-c_4)^2+\delta^2+|\omega|^2\le1$, which leaves only the
origin. So $z^*/m$, measured from $T_{\alpha_3}$ and $T_v$, tends to the
origin and $D(z^*)\to1$. Now \eqref{eq:psixratio} gives
\[
 \kappa\ \le\ \frac{(1+c^4)-1}{2c^2+c^4}=\frac{c^2}{2+c^2}.
\]
Since $c$ is arbitrary, $\kappa$ cannot be positive. This gives the theorem
for $P_6$.

\subsection{Passing to larger positroids}
Let $e$ be a label of $M$ that is neither a loop nor a coloop, and suppose
$C_*\ge c>0$ at all positive weightings of $M$. Fix weights on the other
labels and let $w_e\to0$. The objective tends to that of $M\setminus e$,
padded by zeros. Erasing the column $e$ of a plane in $\overline S_M$ gives a
multiple, of norm at most one, of a plane in
$\overline S_{M\setminus e}$, and
$\overline S_{M\setminus e}\subset\overline S_M$, since a nonnegative plane lies in
$\overline S_M$ exactly when its nonzero coordinates are bases of $M$
\cite[Section 17]{Postnikov}. So $F$ tends to the maximum
for $M\setminus e$. By compactness the maximizers $u$ have a limit point
$u_0$, and
\[
 1-\scor(p)/F\ge c\,(1-\ip p{u_0}^2)\qquad(p\in\overline S_{M\setminus e})
\]
in the limit. A maximizer $p$ for $M\setminus e$ must equal $u_0$. Hence
$M\setminus e$ has a unique maximizer and a coefficient at least $c$ at the
given weights. Duality, in Proposition~\ref{prop:lift}, treats contraction.
Removing a loop or coloop changes nothing. By induction the bound $c$ passes
to every minor, in the inherited cyclic order.

If $M$ has a minor $\mathcal W^3$, $Q_6$ or $P_6$, its order agrees with the one
above up to rotation and reflection
\cite[Section 2.1 and Figure 1]{interior}, and neither
operation changes $C_*$. Then $c$ cannot be positive.
This completes Theorem~\ref{thm:none}.

For $R=10,100,1000$ on $\mathcal W^3$ the second variation at a candidate maximum gives,
numerically, a coefficient close to $2/R$. For $P_6$ it falls from about $.66$
at $h=10$ to about $.012$ at $h=10^4$. It is open whether every weighting of
a whirl has only one maximizer.

\section{Computational checks}
The analytic arguments above do not require numerical optimization.
\texttt{stability\_check.py} checks exact spectra, exterior identities,
the sharp variation, projection and duality.
\texttt{reduction\_check.py} enumerates the two mixed supports directly,
reconstructs both an optimum and a competing plane at two weightings per
support, and checks the effect of omitting the series factor.
\texttt{cut\_check.py} verifies rational and polynomial signs in the
coupled variation, then evaluates the ordered minors of a numerical frame.
\texttt{tree\_check.py} tests all subsets of the leaves of a four-vertex
star with three central weightings, using $\beta_5=(5+\sqrt{29})/2$ in the edge estimate. Those last frame and star evaluations
are numerical consistency checks.
\texttt{whirl\_check.py} verifies \eqref{eq:exchange} symbolically and the planes
of Section~\ref{sec:none} in rational arithmetic at three values of $R$, then
finds a candidate maximum on $\mathcal W^3$ with computed log-coordinate gradient norm below $10^{-45}$.
\texttt{one\_line\_check.py} evaluates the formulas of Section~\ref{sec:psix} and the signs of
the planes $P(z_c)$ to 60 digits, then compares those planes with a candidate maximum on $P_6$.

\processnote

\begingroup\small
\begin{thebibliography}{9}
\bibitem{ARW} F. Ardila, F. Rinc\'on and L. Williams.
\emph{Positroids and non-crossing partitions}.
\href{https://arxiv.org/abs/1308.2698}{arXiv:1308.2698}.
Proposition 5.6 and Theorem 7.6.

\bibitem{GS} F. Grande and R. Sanyal.
\emph{Theta rank, levelness, and matroid minors}.
\href{https://arxiv.org/abs/1408.1262}{arXiv:1408.1262}. Theorem 3.9.

\bibitem{cyclic} A. Guetz.
\emph{The Regular Cyclic Point Maximizes Pl\"ucker Participation on the Positive
Grassmannian}. Preprint, 2026.
\href{https://doi.org/10.5281/zenodo.25050526}{doi:10.5281/zenodo.25050526}.

\bibitem{boundary} A. Guetz.
\emph{The Regular Cyclic Point on the Boundary: Weighted Positivity and
Participation Maxima on Collision Cells}. Preprint, 2026.
\href{https://doi.org/10.5281/zenodo.25271130}{doi:10.5281/zenodo.25271130}.

\bibitem{quantitative} A. Guetz.
\emph{A Quantitative Stability Bound for the Regular Cyclic Maximizer of
Pl\"ucker Participation}. Preprint, 2026.
\href{https://doi.org/10.5281/zenodo.25271114}{doi:10.5281/zenodo.25271114}.

\bibitem{interior} A. Guetz.
\emph{Two excluded minors for interior attainment on positroid cells}.
Preprint, version~1, 2026.
\href{https://doi.org/10.5281/zenodo.25505958}{doi:10.5281/zenodo.25505958}.

\bibitem{FRS} H. Friedman, A. Rosana and B. Sturmfels.
\emph{Distance Optimization in the Grassmannian of Lines}.
\href{https://arxiv.org/abs/2601.22843}{arXiv:2601.22843}.

\bibitem{cuts} A. Guetz.
\emph{Sharp stability across a rank-three Pl\"ucker 2-sum}.
Preprint, 2026.
\href{https://doi.org/10.5281/zenodo.25546349}{doi:10.5281/zenodo.25546349}.

\bibitem{Postnikov} A. Postnikov.
\emph{Total positivity, Grassmannians, and networks}.
\href{https://arxiv.org/abs/math/0609764}{arXiv:math/0609764}.

\bibitem{QR} J. Quail and P. Rombach.
\emph{Positroid envelopes and graphic positroids}. Combinatorial Theory
\textbf{5} (2025), no.~3, article 1.
\href{https://doi.org/10.5070/C65365549}{doi:10.5070/C65365549}.
Corollary 4.1 and Theorem 5.2.
\end{thebibliography}
\endgroup
\end{document}